\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\OG}{\mathcal{O}^*}
\newcommand{\AG}{\mathbb{AG}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\LL}{\mathcal{L}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{Orthogonality graphs of binary subspaces\\ are not weakly perfect in odd dimension at least five}
\hypersetup{pdftitle={Orthogonality graphs of binary subspaces are not weakly perfect in odd dimension at least five},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 27 December 2026}
\maketitle
\begin{abstract}
Let $\OG_n$ be the graph of all nonzero subspaces of $\F^n$ in which two distinct subspaces are adjacent if they are orthogonal for the standard dot product. Nikandish showed that $\OG_n$ describes the annihilating-ideal graph of a finite local ring $R_n$, and asked whether the chromatic number of $\OG_n$ exceeds its clique number for infinitely many~$n$. We show that this holds for every odd $n \ge 5$. For $n = 2k+1$ the difference is at least $2^k/3$, so it is unbounded. The proof averages the number of colors over all maximal totally isotropic subspaces. The result is formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $x\cdot y = \sum_i x_iy_i$ be the standard dot product on $\F^n$. For subspaces $U,W$ of $\F^n$ we write $U \perp W$ if $u\cdot w = 0$ for all $u\in U$ and $w\in W$. Let $\OG_n$ be the graph whose vertices are the nonzero subspaces of $\F^n$, where two distinct subspaces $U$ and $W$ are adjacent if $U\perp W$. Nikandish~\cite{nik} introduced this graph in order to study the \emph{annihilating-ideal graph} $\AG(R)$ of a commutative ring~$R$. The vertices of $\AG(R)$ are the nonzero ideals with nonzero annihilator, and two distinct ideals $I,J$ are adjacent if $IJ = 0$. Behboodi and Rakeei~\cite{br} conjectured that $\AG(R)$ is always \emph{weakly perfect}, which means that its chromatic number $\chi$ is equal to its clique number~$\omega$. For the local ring
\[
R_n = \F[x_1,\dots,x_n,z]/(z^2,\ zx_i,\ x_ix_j\ (i\ne j),\ x_i^2-z)
\]
of order $2^{n+2}$, Nikandish proved that $\AG(R_n)$ arises from $\OG_n$ by adding one vertex that is adjacent to all others. Hence $\chi(\AG(R_n))-\omega(\AG(R_n)) = \chi(\OG_n)-\omega(\OG_n)$. The same paper shows that $\omega(\OG_4) = 4 < 5 = \chi(\OG_4)$, which disproves the conjecture, and that $\omega(\OG_5) = 5 < 8 = \chi(\OG_5)$. Problem~4.4 of~\cite{nik} asks whether $\chi(\OG_n) > \omega(\OG_n)$ holds for infinitely many~$n$.

Let $N(k)$ be the number of nonzero subspaces of $\F^k$. Ma, Nikandish and Zhang~\cite{mnz} proved that $\omega(\OG_n) = \max(n,\,N(\lfloor n/2\rfloor)+(n \bmod 2))$ for all $n\ge1$ and that $\chi(\OG_6) = \omega(\OG_6) = 15$. In a later draft~\cite{mnzgit} they proved $\chi(\OG_7) \ge 19$, while $\omega(\OG_7) = 16$. In both texts Problem~4.4 is listed as open. We answer it.

\begin{theorem}\label{thm:main}
Let $k\ge2$ and $n = 2k+1$. Then $\omega(\OG_n) = N(k)+1$ and
\[
\chi(\OG_n) \ \ge\ N(k)+1+\frac{2^k}3 .
\]
\end{theorem}

\begin{corollary}
For every odd $n\ge5$ the graphs $\OG_n$ and $\AG(R_n)$ are not weakly perfect. The difference $\chi(\AG(R_n))-\omega(\AG(R_n))$ is unbounded.
\end{corollary}

For $n = 5,7,9,11,13$ the clique numbers are $5,16,67,374,2825$, and Theorem~\ref{thm:main} gives, after rounding up, the lower bounds $7,19,73,385,2847$ for the chromatic numbers. For $n=7$ this is the bound of~\cite{mnzgit}, which was obtained there by a separate analysis of the color classes.

\section{Proof}
Let $k\ge2$ and $n = 2k+1$. Let $\one\in\F^n$ be the all-ones vector, and let $E = \{x\in\F^n : x\cdot\one = 0\}$. We have $x\cdot x = x\cdot\one$ for all~$x$, and $\one\cdot\one = 1$ since $n$ is odd. So $E$ has dimension $2k$ and consists of the vectors with $x\cdot x = 0$. A subspace $M$ is \emph{totally isotropic} if $M\perp M$. Such a subspace is contained in $E$, and its dimension is at most $n/2$, hence at most~$k$. Let $\LL$ be the set of all totally isotropic subspaces of dimension~$k$. It is not empty, since it contains the span of $e_1+e_2,\,e_3+e_4,\dots,e_{2k-1}+e_{2k}$, where $e_1,\dots,e_n$ is the standard basis.

\begin{lemma}\label{lem:count}
There are positive integers $a$ and $b$ such that every nonzero $p\in E$ lies in exactly $a$ members of~$\LL$, and any two distinct nonzero $p,q\in E$ with $p\cdot q = 0$ lie together in exactly $b$ members of~$\LL$. Moreover,
\[
|\LL| = (2^k+1)\,a,\qquad a = (2^{k-1}+1)\,b .
\]
\end{lemma}
\begin{proof}
For $c\in E$ let $t_c(x) = x+(c\cdot x)c$. Since $c\cdot c = 0$, this map is an involution and preserves the dot product, so it permutes~$\LL$. If $q,r\in E$ and $q\cdot r = 1$, then $t_{q+r}(q) = r$, and $t_{q+r}$ fixes every vector that is orthogonal to $q$ and~$r$.

Fix $s\in E$, where $s = 0$ is allowed, and let $Q$ be the set of all $q\in E\setminus\{0,s\}$ with $q\cdot s = 0$. We claim that the number of members of $\LL$ that contain $s$ and $q$ is the same for all $q\in Q$. Let $q,q'\in Q$, and let $H$ be the space of all $x \in E$ with $s\cdot x = 0$. The vectors $\one$ and $\one+s$ are not in~$E$, so $q$ and $q'$ are not in the span of $\one$ and~$s$. Hence $x\mapsto q\cdot x$ and $x\mapsto q'\cdot x$ are nonzero on~$H$. A vector space is not the union of two proper subspaces, so there is an $r\in H$ with $q\cdot r = q'\cdot r = 1$. Then $t_{q+r}$ and $t_{q'+r}$ both fix~$s$, and they map $q$ and $q'$, respectively, to~$r$. This proves the claim.

For $s = 0$ we get the number~$a$. Counting the pairs $(p,M)$ with $0\ne p\in M\in\LL$ in two ways gives $(4^k-1)a = (2^k-1)|\LL|$, which is the first equation. Now let $s\ne0$. By the claim, all $q\in Q$ lie together with $s$ in the same number $b_s$ of members of~$\LL$. The set $Q$ has $2^{2k-1}-2$ elements, and each of the $a$ members of $\LL$ through $s$ contains $2^k-2$ of them. So
\[
(2^{2k-1}-2)\,b_s = (2^k-2)\,a .
\]
Since $2^{2k-1}-2 = (2^k-2)(2^{k-1}+1)$ and $k\ge2$, this gives $a = (2^{k-1}+1)b_s$, and $b_s$ does not depend on~$s$. Finally $a>0$ since $\LL\ne\emptyset$.
\end{proof}

\begin{lemma}\label{lem:meet}
Let $A\subseteq E\setminus\{0\}$ be a set of pairwise orthogonal vectors. Then at least
\[
\frac{2^{k-1}+1}{3\cdot2^{k-1}-1}\;a\,|A|
\]
members of $\LL$ contain an element of~$A$.
\end{lemma}
\begin{proof}
We may assume $A\ne\emptyset$. The span of $A$ is totally isotropic, so it has at most $2^k$ elements, and $|A|\le2^k-1$. Let $m$ be the number of members of $\LL$ that meet~$A$. By Lemma~\ref{lem:count},
\[
\sum_{M\in\LL}|M\cap A| = a|A|,\qquad
\sum_{M\in\LL}|M\cap A|^2 = a|A|+b|A|(|A|-1) = \frac{2^{k-1}+|A|}{2^{k-1}+1}\;a|A| .
\]
By the Cauchy--Schwarz inequality the square of the first sum is at most $m$ times the second one. Hence $m \ge a|A|(2^{k-1}+1)/(2^{k-1}+|A|)$, and the assertion follows from $|A|\le2^k-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Cliques.} Let $M\in\LL$. The $N(k)$ nonzero subspaces of $M$ are pairwise adjacent, and all of them are adjacent to the line spanned by~$\one$, which is not contained in~$M$. So $\omega(\OG_n)\ge N(k)+1$. The opposite inequality is part of the formula of~\cite{mnz}, since $N(k)+1\ge2k+1$ for $k\ge2$.

\emph{Colorings.} Let a proper coloring of $\OG_n$ with $c$ colors be given. For $m\in E$ let $g(m)$ be the color of the line spanned by $\one+m$. We have $\one+m\ne0$ since $\one\notin E$. For $m,m'\in E$,
\begin{equation}\label{eq:odd}
(\one+m)\cdot(\one+m') = 1+m\cdot m' .
\end{equation}
If $m\cdot m' = 1$, then $m\ne m'$, and the lines spanned by $\one+m$ and $\one+m'$ are adjacent by~\eqref{eq:odd}. So the vectors in a color class of $g$ are pairwise orthogonal.

Let $M\in\LL$ and $m\in M$. For $u\in M$ we have $u\cdot(\one+m) = 0$. So the line spanned by $\one+m$ is adjacent to every nonzero subspace of~$M$. These subspaces have $N(k)$ different colors, and none of these colors is in $g(M)$. Therefore
\begin{equation}\label{eq:c}
c \ \ge\ N(k)+|g(M)|\qquad(M\in\LL).
\end{equation}

We now average $|g(M)|$ over $M\in\LL$. The sum $\sum_{M}|g(M)|$ counts, for each color $\alpha$, the members of $\LL$ that meet the class $A_\alpha = g^{-1}(\alpha)$. The color $\alpha_0 = g(0)$ occurs on every~$M$. By~\eqref{eq:odd} and the bound for totally isotropic subspaces, $|A_{\alpha_0}|\le2^k$, so the other classes together contain at least $4^k-2^k$ vectors. None of them contains~$0$. By Lemma~\ref{lem:meet} and Lemma~\ref{lem:count},
\[
\frac1{|\LL|}\sum_{M\in\LL}|g(M)| \ \ge\ 1+\frac{a}{|\LL|}\cdot\frac{(4^k-2^k)(2^{k-1}+1)}{3\cdot2^{k-1}-1}
= 1+\frac{2^k(2^k-1)(2^k+2)}{(2^k+1)(3\cdot2^k-2)} .
\]
With $x = 2^k\ge4$ we have $3(x-1)(x+2)-(x+1)(3x-2) = 2x-4>0$. So the right-hand side is larger than $1+2^k/3$, and by~\eqref{eq:c} we get $c\ge N(k)+1+2^k/3$.
\end{proof}

\begin{remark}
The argument needs the vector $\one$ outside of $E$, so it does not apply for even~$n$. For $n = 4$ one has $\chi>\omega$, but for $n = 6$ one has $\chi = \omega$ by~\cite{mnz}. We do not know whether $\chi(\OG_n)>\omega(\OG_n)$ for even $n\ge8$. Our bound is not sharp for $n = 5$, where the chromatic number is~$8$.
\end{remark}

\section{Formalization in Lean~4}\label{sec:formal}
{\raggedright Theorem~\ref{thm:main} and the statements on the rings $R_n$ are formalized in Lean~4 (v4.36.0)~\cite{lean} with Mathlib~\cite{mathlib}. The definitions of $\OG_n$, $R_n$, $\AG(R)$ and weak perfection, the relation between $\AG(R_n)$ and $\OG_n$, and a general upper bound for cliques in $\OG_n$ come from the formalization of~\cite{nik} in the repository \emph{formal-papers-2026}~\cite{fp}. The code is in the directory \path{subspace-orthogonality-coloring} of \url{https://github.com/wray-lee/oeis-conjectures-lean} at commit \texttt{195a2402dbc43016c33a21f9baf7c4c4a3a60f23}. The main theorems are:\par}
{\footnotesize
\begin{verbatim}
theorem Orth.chromatic_gap (k : N) (hk : 2 <= k) :
    (nonzeroSubspaceOrthogGraph (2 * k + 1)).cliqueNum = N k + 1 /\
      forall c : N, (nonzeroSubspaceOrthogGraph (2 * k + 1)).Colorable c ->
        ((N k + 1 : N) : Q) + 2 ^ k / 3 <= c
theorem Orth.not_weaklyPerfect {n : N} (hn : Odd n) (h5 : 5 <= n) :
    not IsWeaklyPerfect (annihilatingIdealGraph (NikandishRing n))
theorem Orth.infinite_not_weaklyPerfect :
    {n : N | ((annihilatingIdealGraph (NikandishRing n)).cliqueNum : ENat) <
      (annihilatingIdealGraph (NikandishRing n)).chromaticNumber}.Infinite
\end{verbatim}
}
(ASCII notation is used above for readability; the Lean source uses Unicode symbols. As a function, \texttt{N k} is the sum of the Gaussian binomial coefficients $\binom ki_2$ for $1\le i\le k$, which is the number of nonzero subspaces of~$\F^k$; as a type, \texttt{N} stands for the natural numbers.) The theorem \texttt{Orth.ring\_gap} states the bound of Theorem~\ref{thm:main} for $\AG(R_n)$. The file \path{Proofs/Check/OrCheck.lean} runs \texttt{\#print axioms} on these theorems and outputs only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, no \texttt{native\_decide}, and no additional axiom. A Python script in the same directory checks Lemma~\ref{lem:count} and the average of $|g(M)|$ for random partitions in the cases $k\le3$. The values $\chi(\OG_5) = 8$ and $\chi(\OG_6) = 15$ are quoted from the literature.

We searched for earlier results on 27 December 2026 on arXiv, Zenodo, and GitHub, and with a web search. We found no earlier answer to Problem~4.4 of~\cite{nik}.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic, and Gemini, Google, which reviewed the first version) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}